\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.85in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Divisibility of the terms of OEIS A131685 by 2 and 3},
  pdfauthor={Responsible person: Yufeng Liu}}
\newtheorem{theorem}{Theorem}
\title{Divisibility of the terms of OEIS A131685 by 2 and 3}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{2 January 2027}

\begin{document}
\maketitle

\begin{abstract}
For $n\ge1$ let $a(n)$ be the smallest positive integer $m$ such that $m\prod_{k=1}^n(i^k+k)/n!$ is an integer for every $i\ge0$ (sequence A131685 of the OEIS). A comment in the entry, due to A.~R.~Povolotsky (2007), says that no term appears to be divisible by~$3$. We show that this is false: the smallest $n$ with $3\mid a(n)$ is $n=246$, and $3\mid a(3^E)$ for every $E\ge6$, so infinitely many terms are divisible by~$3$. In contrast, every term is odd. The results are formally verified in Lean~4.
\end{abstract}

Put $P_n(i)=\prod_{k=1}^n(i^k+k)$. The entry~\cite{oeis} links a table of $a(n)$ for $n\le100$ and contains the comment ``It appears that none of the terms are divisible by 3.''

\begin{theorem}
$3$ divides $a(246)$, and $3$ does not divide $a(n)$ for any $n<246$.
\end{theorem}

\begin{theorem}\label{inf}
$3$ divides $a(3^E)$ for every $E\ge6$. In particular, infinitely many terms of A131685 are divisible by~$3$.
\end{theorem}

\begin{proof}[Proof of Theorem~1]
Call $m$ \emph{good} for $n$ if $n!\mid mP_n(i)$ for all $i\ge0$; thus $a(n)$ is the least positive good $m$. Write $v$ for the exponent of~$3$.

\emph{The case $n=246$.} By Legendre's formula $v(246!)=82+27+9+3+1=122$. For $e=1,2,3,4$ the number of $k\le246$ with $3^e\mid2^k+k$ equals $\lfloor246/3^e\rfloor$, that is $82,27,9,3$, but the first $k$ with $3^5\mid2^k+k$ is $k=277$, so the last term $\lfloor246/243\rfloor=1$ is not matched and $v(P_{246}(2))=121$. Hence $246!\mid mP_{246}(2)$ forces $3\mid m$.

\emph{The case $n<246$.} Let $N_e(i,n)$ be the number of $k\le n$ with $3^e\mid i^k+k$. Clearly
\[v(P_n(i))\ \ge\ \sum_{e=1}^{5}N_e(i,n),\qquad v(n!)=\sum_{e=1}^{5}\lfloor n/3^e\rfloor .\]
For $e\le5$ the condition $3^e\mid i^k+k$ depends on $i$ only modulo $243$. A finite computation over the $243$ residues of $i$ and all $n\le245$ shows that
\[\sum_{e=1}^{5}N_e(i,n)\ \ge\ \sum_{e=1}^{5}\lfloor n/3^e\rfloor .\]
So $3^{v(n!)}$ divides $P_n(i)$ for every $i$. Now let $m$ be good for $n$ with $3\mid m$. The $3$-part of $n!$ divides $P_n(i)$, hence $(m/3)P_n(i)$. The part of $n!$ prime to $3$ divides $mP_n(i)=3\,(m/3)P_n(i)$, hence $(m/3)P_n(i)$. So $m/3$ is good, and therefore the least good $m$ is not divisible by~$3$.
\end{proof}

\section*{Proof of Theorem~\ref{inf}}
For $i\equiv2\pmod3$, $m\ge1$ and $n\ge0$ let $G_m(i,n)$ be the number of $k\le n$ with $3^m\mid i^k+k$.

\emph{Representatives.} Since $i^2\equiv1\pmod3$, we have $i^{2\cdot3^m}\equiv1\pmod{3^{m+1}}$. For each parity $s\in\{0,1\}$ the integers $x\equiv s\pmod2$ with $3^m\mid i^x+x$ form one residue class $A_{m,s}$ modulo $M_m=2\cdot3^m$. For $m=1$ this is a direct check ($A_{1,0}=2$, $A_{1,1}=1$). For the step, let $x=A+M_mt$ with $A=A_{m,s}\in[0,M_m)$ and $i^A+A=3^mr$. Then $i^x+x\equiv3^m(r+2t)\pmod{3^{m+1}}$, so the condition is $t\equiv r\pmod3$. Hence $A_{m+1,s}=A+M_m(r\bmod3)$.

\emph{Lifting one digit.} Replacing $i$ by $i'=i+3^mc$ does not change the classes of level $\le m$. At level $m+1$, with $A=A_{m,s}$, one has $i'^A\equiv i^A+A\,i^{A-1}3^mc\pmod{3^{m+1}}$, and $A\,i^{A-1}\equiv1\pmod3$ in both parities. So $A_{m+1,s}(i')=A+M_m((r+c)\bmod3)$.

\emph{Periodicity.} As $3^E-3^m$ is a multiple of $M_m$ for $m\le E$, counting the two classes gives
\begin{equation}\label{per}G_m(i,3^E)+1=3^{E-m}+G_m(i,3^m)\qquad(1\le m\le E).\end{equation}

\emph{The choice of $i$.} We claim that for every $E\ge6$ there is $i\equiv2\pmod3$ with $S_E(i)=\sum_{m=1}^EG_m(i,3^m)<E$. For $E=6$ a finite computation gives $S_6(2)<6$. Let $i$ work for $E$, and choose $c$ with $(r+c)\bmod3=2$, where $r$ belongs to the parity $s=0$ at level $E$. Then $A_{E+1,0}(i')=A+2M_E\ge4\cdot3^E>3^{E+1}$, so there is no even solution at level $E+1$ up to $3^{E+1}$, and at most one odd one because $M_{E+1}=2\cdot3^{E+1}$. So $G_{E+1}(i',3^{E+1})\le1$ and $S_{E+1}(i')\le S_E(i)+1<E+1$, as the lower levels are unchanged.

\emph{Conclusion.} Take such an $i$. Choose $c$ with $(r_s+c)\bmod3\ne0$ for both parities $s$ at level $E$, which is possible because each parity excludes one value of $c$. For $j=i+3^Ec$ both representatives of level $E+1$ are at least $M_E>3^E$, so $G_e(j,3^E)=0$ for all $e>E$, while $S_E(j)=S_E(i)<E$. With $n=3^E$ and \eqref{per},
\[v(P_n(j))=\sum_{m=1}^EG_m(j,n)=\sum_{m=1}^E3^{E-m}-E+S_E(j)<\sum_{m=1}^E3^{E-m}=v(n!).\]
Hence $n!\mid a(n)P_n(j)$ forces $3\mid a(n)$. \qed

\begin{theorem}\label{odd}
Every term of A131685 is odd.
\end{theorem}

\begin{proof}
It suffices to show that $2^{v_2(n!)}$ divides $P_n(i)$ for all $n$ and $i$: then, as in the second part of the proof of Theorem~1, an even good $m$ can be halved. If $i$ is even, then $2^{v_2(k)}$ divides $i^k$ because $v_2(k)<k$, so $v_2(i^k+k)\ge v_2(k)$ for every $k\ge1$; summing over $k\le n$ gives the claim. Let $i$ be odd and $e\ge0$. Then $i^{2^e}\equiv1\pmod{2^{e+1}}$, so $x\mapsto i^x+x$ has period $2^e$ modulo $2^e$. It is injective on a period: if $0\le x<y<2^m$, $d=y-x$ and $e=v_2(d)<m$, then $i^d\equiv1\pmod{2^{e+1}}$, whence $(i^y+y)-(i^x+x)\equiv d\not\equiv0\pmod{2^{e+1}}$. So every block of $2^m$ consecutive integers contains exactly one $k$ with $2^m\mid i^k+k$, there are at least $\lfloor n/2^m\rfloor$ such $k\le n$, and $v_2(P_n(i))\ge\sum_{m\ge1}\lfloor n/2^m\rfloor=v_2(n!)$.
\end{proof}

\section*{Formal verification}
The three theorems are verified in Lean~4 (v4.36.0) with Mathlib v4.36.0, as \path{A131685.isLeast_three_dvd}, \path{A131685.three_dvd_pow}, \path{A131685.infinite_three_dvd} and \path{A131685.odd_a} in the file \path{Proofs/A131685.lean} of
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}\\
commit \texttt{429bc1d94280b1d824464173a2eedecdb199ed5d}
\end{center}
The finite computations are carried out by the Lean kernel, and the only axioms used are \path{propext}, \path{Classical.choice} and \path{Quot.sound}.

\section*{Acknowledgments}
This note and its Lean~4 formalization were primarily generated with Claude and other AI models under the direction of the responsible person, Yufeng Liu, who takes responsibility for it. No human author is claimed.

\end{document}